\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Univariate Polynomials over Commutative Rings and Fields: Euclidean Division, B\'ezout Identity, Root Bounds, and Lagrange Interpolation in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{Polynomials.lean}, namespace \texttt{PolynomialTheory}) developing the core algebraic, structural, and algorithmic theory of univariate polynomials over commutative rings, integral domains, and fields. Starting from explicit typeclass definitions of commutative rings, integral domains, and fields, we represent univariate polynomials as canonically trimmed coefficient lists with no trailing zero and verify: (i) the commutative ring structure on $R[X]$ via Cauchy-product identities, together with evaluation as a ring homomorphism (\texttt{eval\_add}, \texttt{eval\_mul}, \texttt{eval\_pow}) and polynomial composition (\texttt{eval\_comp}); (ii) degree and leading-coefficient laws, including $\deg(p+q) \le \max(\deg p, \deg q)$ and $\deg(pq) = \deg p + \deg q$ over integral domains, establishing that $R[X]$ is an integral domain whenever $R$ is; (iii) the Euclidean division algorithm over any field $K$ with existence (\texttt{divMod\_spec}) and uniqueness (\texttt{divMod\_unique}) of quotient and remainder; (iv) the Remainder Theorem (\texttt{remainder\_theorem}) and Factor Theorem (both over general commutative rings via \texttt{factor\_theorem\_domain} and over fields via \texttt{factor\_theorem}); (v) the Root Bound Theorem (\texttt{card\_roots\_le\_natDegree}) and Identity Theorem (\texttt{identity\_theorem}) over arbitrary integral domains; (vi) Lagrange interpolation proving existence and uniqueness of the interpolating polynomial of degree $< n$ at $n$ distinct nodes (\texttt{lagrange\_exists}, \texttt{lagrange\_unique}, \texttt{lagrange\_exists\_unique}, \texttt{lagrange\_exists\_fin}); and (vii) the extended Euclidean algorithm yielding B\'ezout's identity and monic greatest common divisors in $K[X]$ (\texttt{egcd\_spec}, \texttt{poly\_bezout\_identity}, \texttt{poly\_bezout\_monic}). All 29 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
Univariate polynomial rings form one of the foundational pillars of commutative algebra, number theory, and computer algebra \cite{dummit2004,lang2002,gathen2013}. Over a commutative ring $R$, polynomials carry a canonical ring structure together with evaluation homomorphisms and composition; over an integral domain $R$, degree additivity ensures that $R[X]$ inherits the integral domain property and bounds the number of distinct roots of a nonzero polynomial by its degree; and over a field $K$, Euclidean division turns $K[X]$ into a Euclidean domain supporting the extended Euclidean algorithm, B\'ezout's identity, and Lagrange interpolation.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{Polynomials.lean}, namespace \texttt{PolynomialTheory}) with zero Mathlib or external package dependencies. Every theorem is checked directly by the Lean~4.37.1 kernel; the verbatim verification output and 29-declaration \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Algebraic Hierarchy and Canonical Polynomials}

We define three self-contained typeclasses over $\mathsf{Type}$:
\begin{itemize}
\item \texttt{CommRing R}: operations $0, 1, +, -, \cdot$ satisfying the commutative ring axioms, with subtraction $a - b := a + (-b)$ and natural-number powers \texttt{rpow}.
\item \texttt{IntegralDomain R}: extends \texttt{CommRing R} with $0 \ne 1$ and $ab = 0 \implies a = 0 \lor b = 0$, deriving cancellation laws (\texttt{mul\_left\_cancel}, \texttt{mul\_right\_cancel}) and \texttt{rpow\_ne\_zero}.
\item \texttt{Field K}: extends \texttt{CommRing K} with $0 \ne 1$, an inverse map $\mathrm{inv} : K \to K$ satisfying $\mathrm{inv}(0) = 0$, and $a \cdot \mathrm{inv}(a) = 1$ for $a \ne 0$. An instance \texttt{fieldToDomain} embeds every field into \texttt{IntegralDomain}.
\end{itemize}

\begin{definition}[Canonical Coefficient Representation]
Let $R$ be a commutative ring with decidable equality. Define the recursive trimming function $\mathrm{trim} : \mathsf{List}\,R \to \mathsf{List}\,R$ by $\mathrm{trim}([]) = []$ and
\[
\mathrm{trim}(a :: as) =
\begin{cases}
[] & \text{if } \mathrm{trim}(as) = [] \text{ and } a = 0,\\
[a] & \text{if } \mathrm{trim}(as) = [] \text{ and } a \ne 0,\\
a :: \mathrm{trim}(as) & \text{if } \mathrm{trim}(as) \ne [].
\end{cases}
\]
A polynomial $p : \mathrm{Poly}\,R$ is a dependent pair consisting of a list $\mathrm{coeffs} : \mathsf{List}\,R$ and a proof that if $\mathrm{coeffs} \ne []$ then its last element is nonzero.
\end{definition}

Defining the raw $n$-th coefficient selector \texttt{coeffList} and proving \texttt{coeffList\_trim} and \texttt{eq\_of\_coeffList\_eq} yields coefficient extensionality (\texttt{ext\_coeff}): two polynomials $p, q : \mathrm{Poly}\,R$ are equal if and only if $p.\mathrm{coeff}(n) = q.\mathrm{coeff}(n)$ for all $n \in \mathbb{N}$. Note that \texttt{ext\_coeff} uses only \texttt{propext}.

We define \texttt{zero}, \texttt{one}, \texttt{C} (constant embedding), \texttt{X} (indeterminate), \texttt{add}, \texttt{neg}, \texttt{scale}, and \texttt{mul} by applying \texttt{ofList} (which trims) to list-level operations. Using the finite prefix sum \texttt{sumLt} and a triangular-sum swap lemma (\texttt{sumLt\_tri\_swap}) together with index reversal (\texttt{sumLt\_rev}), we establish the Cauchy-product formula
\[
(p \cdot q).\mathrm{coeff}(n) = \sum_{i=0}^{n} p.\mathrm{coeff}(i) \cdot q.\mathrm{coeff}(n - i)
\]
(\texttt{coeff\_mul}) and verify the full \texttt{CommRing (Poly R)} instance.

\section{Evaluation, Composition, and Degree Laws}

Evaluation is defined recursively on coefficient lists by Horner's rule: $\mathrm{evalList}([], x) = 0$ and $\mathrm{evalList}(a :: as, x) = a + x \cdot \mathrm{evalList}(as, x)$. Setting $\mathrm{eval}(p, x) := \mathrm{evalList}(p.\mathrm{coeffs}, x)$, we prove \texttt{evalList\_trim} and deduce that evaluation is a ring homomorphism (\texttt{eval\_zero}, \texttt{eval\_one}, \texttt{eval\_C}, \texttt{eval\_X}, \texttt{eval\_add}, \texttt{eval\_neg}, \texttt{eval\_sub}, \texttt{eval\_scale}, \texttt{eval\_mul}, \texttt{eval\_pow}). Polynomial composition \texttt{comp p q} is defined recursively over $p.\mathrm{coeffs}$ and satisfies
\[
\mathrm{eval}(\mathrm{comp}(p, q), x) = \mathrm{eval}(p, \mathrm{eval}(q, x))
\]
(\texttt{eval\_comp}).

We define $\mathrm{natDegree}(p) := p.\mathrm{coeffs}.\mathrm{length} - 1$ (so $\mathrm{natDegree}(0) = 0$) and $\mathrm{leadingCoeff}(p)$ to be $0$ if $p.\mathrm{coeffs} = []$ and the last element otherwise.

\begin{theorem}[Degree Laws and Integral Domain Inheritance]
\leavevmode
\begin{enumerate}
\item Over any commutative ring $R$ with decidable equality: $\mathrm{natDegree}(p+q) \le \max(\mathrm{natDegree}\,p, \mathrm{natDegree}\,q)$ (\texttt{natDegree\_add\_le}), $\mathrm{natDegree}(p-q) \le \max(\mathrm{natDegree}\,p, \mathrm{natDegree}\,q)$ (\texttt{natDegree\_sub\_le}), $\mathrm{natDegree}(\mathrm{scale}\,c\,p) \le \mathrm{natDegree}\,p$ (\texttt{natDegree\_scale\_le}), $\mathrm{natDegree}(pq) \le \mathrm{natDegree}\,p + \mathrm{natDegree}\,q$ (\texttt{natDegree\_mul\_le}), and
\[
(pq).\mathrm{coeff}(\mathrm{natDegree}\,p + \mathrm{natDegree}\,q) = \mathrm{leadingCoeff}(p) \cdot \mathrm{leadingCoeff}(q)
\]
(\texttt{coeff\_mul\_add\_natDegree}).
\item Over any integral domain $R$ with decidable equality: if $p \ne 0$ and $q \ne 0$, then $pq \ne 0$ (\texttt{mul\_ne\_zero\_poly}) and $\mathrm{natDegree}(pq) = \mathrm{natDegree}\,p + \mathrm{natDegree}\,q$ (\texttt{natDegree\_mul\_eq}). Hence $\mathrm{leadingCoeff}(pq) = \mathrm{leadingCoeff}(p)\cdot\mathrm{leadingCoeff}(q)$ (\texttt{leadingCoeff\_mul}), $\mathrm{Poly}\,R$ is an integral domain (\texttt{polyIntegralDomain}), and $\mathrm{natDegree}(p^n) = n \cdot \mathrm{natDegree}\,p$ for $p \ne 0$ (\texttt{natDegree\_pow\_eq}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), all coefficients beyond $\max(\deg p, \deg q)$ vanish for $p+q$, and in the Cauchy sum for $(pq).\mathrm{coeff}(n)$ with $n > \deg p + \deg q$ every term has either $i > \deg p$ or $n - i > \deg q$. At $n = \deg p + \deg q$, the unique potentially nonzero summand occurs at $i = \deg p$ (\texttt{sumLt\_eq\_single}). For (2), since $\mathrm{leadingCoeff}(p) \ne 0$ and $\mathrm{leadingCoeff}(q) \ne 0$ in an integral domain, their product is nonzero, giving both $pq \ne 0$ and exact degree equality. Power degree follows by induction on $n$.
\end{proof}

\section{Euclidean Division, Remainder, and Factor Theorems}

Over any commutative ring $R$, the linear polynomial $X - C(a)$ is monic, allowing us to prove directly by induction on coefficient lists (\texttt{dvd\_sub\_C\_eval}) that
\[
(X - C(a)) \mid (p - C(\mathrm{eval}(p, a))).
\]
Indeed, writing $p = C(c) + X \cdot q$ yields the identity
\[
p - C(c + a\,\mathrm{eval}(q, a)) = (X - C(a)) \cdot C(\mathrm{eval}(q, a)) + X \cdot (q - C(\mathrm{eval}(q, a))).
\]
This immediately yields the Factor Theorem over arbitrary commutative rings (\texttt{factor\_theorem\_domain}): $\mathrm{eval}(p, a) = 0 \iff (X - C(a)) \mid p$.

\begin{theorem}[Euclidean Division over Fields]
Let $K$ be a field with decidable equality, and let $p, g \in K[X]$ with $g \ne 0$.
\begin{enumerate}
\item The recursive algorithm $\mathrm{divMod}(p, g) = (q, r)$ (terminating by well-founded recursion on $p.\mathrm{coeffs}.\mathrm{length}$) satisfies $p = qg + r$ and either $r = 0$ or $\mathrm{natDegree}(r) < \mathrm{natDegree}(g)$ (\texttt{divMod\_spec}).
\item The pair $(q, r)$ is unique: if $p = q_1 g + r_1 = q_2 g + r_2$ with each $r_i$ either $0$ or of degree $< \mathrm{natDegree}(g)$, then $q_1 = q_2$ and $r_1 = r_2$ (\texttt{divMod\_unique}).
\item Writing $\mathrm{pmod}(p, g) := (\mathrm{divMod}(p, g)).2$, we have $\mathrm{pmod}(p, g) = 0 \iff g \mid p$ (\texttt{pmod\_eq\_zero\_iff\_dvd}).
\item \emph{Remainder and Factor Theorems:} For every $a \in K$, $\mathrm{pmod}(p, X - C(a)) = C(\mathrm{eval}(p, a))$ (\texttt{remainder\_theorem}) and $\mathrm{eval}(p, a) = 0 \iff (X - C(a)) \mid p$ (\texttt{factor\_theorem}).
\end{enumerate}
\end{theorem}
\begin{proof}
At each step of \texttt{divMod}, when $p.\mathrm{coeffs}.\mathrm{length} \ge g.\mathrm{coeffs}.\mathrm{length}$, we subtract $t \cdot g$ where $t = \mathrm{monomial}(\mathrm{lc}(p)\,\mathrm{lc}(g)^{-1},\, \deg p - \deg g)$. The coefficient at $\deg p$ cancels identically and all higher coefficients vanish, strictly decreasing \texttt{coeffs.length} (\texttt{divMod\_step\_length\_lt}). For uniqueness, $(q_1 - q_2)g = r_2 - r_1$; if $q_1 \ne q_2$ then the left-hand side is nonzero of degree $\deg(q_1 - q_2) + \deg g \ge \deg g$, contradicting that the right-hand side is either $0$ or of degree $< \deg g$. The Remainder Theorem follows from uniqueness applied to $p - C(\mathrm{eval}(p, a)) = q(X - C(a))$, since $\deg C(\mathrm{eval}(p, a)) = 0 < 1 = \deg(X - C(a))$.
\end{proof}

\section{Root Bounds and the Identity Theorem}

\begin{theorem}[Root Bound and Identity Theorem]
Let $R$ be an integral domain with decidable equality.
\begin{enumerate}
\item If $p \in R[X]$ is nonzero and $rs : \mathsf{List}\,R$ is a duplicate-free list of roots of $p$, then $|rs| \le \mathrm{natDegree}(p)$ (\texttt{card\_roots\_le\_natDegree}).
\item If $rs$ is duplicate-free, every $r \in rs$ is a root of $p$, and $\mathrm{natDegree}(p) < |rs|$, then $p = 0$ (\texttt{eq\_zero\_of\_many\_roots}).
\item If $p, q \in R[X]$ satisfy $\mathrm{natDegree}(p) < |xs|$ and $\mathrm{natDegree}(q) < |xs|$ and agree at every point of a duplicate-free list $xs$, then $p = q$ (\texttt{identity\_theorem}).
\end{enumerate}
\end{theorem}
\begin{proof}
We proceed by induction on $rs$ generalizing $p$. For $rs = a :: as$, \texttt{factor\_theorem\_domain} yields $q \in R[X]$ with $p = (X - C(a))q$. Since $p \ne 0$, we have $q \ne 0$ and $\deg p = 1 + \deg q$. For every $r \in as$, we have $r \ne a$ (by duplicate-freeness) and $(r - a)q(r) = p(r) = 0$; because $R$ is an integral domain and $r - a \ne 0$, we get $q(r) = 0$. The induction hypothesis gives $|as| \le \deg q$, hence $|rs| = |as| + 1 \le 1 + \deg q = \deg p$. Parts (2) and (3) follow immediately by contradiction and by applying (2) to $p - q$, using $\deg(p - q) \le \max(\deg p, \deg q) < |xs|$.
\end{proof}

\section{Lagrange Interpolation over Fields}

Given a field $K$ with decidable equality, a list of distinct nodes $xs : \mathsf{List}\,K$, and a target function $y : K \to K$, define for each $x \in xs$ the numerator polynomial
\[
N_x := \prod_{b \in xs \setminus \{x\}} (X - C(b)), \qquad D_x := \mathrm{eval}(N_x, x),
\]
and the scaled Lagrange basis term $L_x := \mathrm{scale}(y(x) \cdot D_x^{-1},\, N_x)$, setting
\[
\mathrm{lagrangePoly}(xs, y) := \sum_{x \in xs} L_x.
\]
Since $xs$ is duplicate-free, $x \notin xs.\mathrm{erase}(x)$, so $D_x \ne 0$ (\texttt{eval\_polyProd\_map\_ne\_zero}) and $\mathrm{eval}(L_x, x) = y(x)$ (\texttt{eval\_lagrangeTerm\_self}), whereas for any $z \in xs$ with $z \ne x$ we have $z \in xs.\mathrm{erase}(x)$ and $\mathrm{eval}(L_x, z) = 0$ (\texttt{eval\_lagrangeTerm\_other}).

\begin{theorem}[Lagrange Interpolation]
Let $K$ be a field with decidable equality, $xs : \mathsf{List}\,K$ duplicate-free and nonempty, and $y : K \to K$.
\begin{enumerate}
\item There exists $p \in K[X]$ with $\mathrm{natDegree}(p) < |xs|$ such that $\mathrm{eval}(p, x) = y(x)$ for all $x \in xs$ (\texttt{lagrange\_exists}).
\item Such a polynomial is unique (\texttt{lagrange\_unique}, \texttt{lagrange\_exists\_unique}).
\item Equivalently, for any $n > 0$, injective node map $xs : \mathrm{Fin}\,n \to K$, and values $ys : \mathrm{Fin}\,n \to K$, there exists $p \in K[X]$ with $\mathrm{natDegree}(p) < n$ and $\mathrm{eval}(p, xs(i)) = ys(i)$ for all $i \in \mathrm{Fin}\,n$ (\texttt{lagrange\_exists\_fin}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), each term $L_x$ satisfies $\deg L_x \le |xs.\mathrm{erase}(x)| = |xs| - 1$, so by \texttt{natDegree\_polySum\_le} their sum satisfies $\deg p \le |xs| - 1 < |xs|$. Evaluation at $z \in xs$ isolates the single term $L_z$ via \texttt{eval\_lagrangePoly\_aux}, yielding $y(z)$. Uniqueness (2) follows directly from \texttt{identity\_theorem}. For (3), we form the duplicate-free list $\mathrm{List.ofFn}\,xs$ (\texttt{nodup\_ofFn\_of\_inj}) and apply (1) with a fiber-selecting value function.
\end{proof}

\section{Extended Euclidean Algorithm and B\'ezout's Identity}

Over a field $K$ with decidable equality, define \texttt{egcd : Poly K $\to$ Poly K $\to$ Poly K $\times$ Poly K $\times$ Poly K} by well-founded recursion on $b.\mathrm{coeffs}.\mathrm{length}$:
\begin{itemize}
\item If $b = 0$, return $(a, 1, 0)$.
\item Otherwise, let $(q, r) = \mathrm{divMod}(a, b)$ and $(g, s, t) = \mathrm{egcd}(b, r)$, and return $(g, t, s - tq)$.
\end{itemize}
Termination holds because either $r = 0$ (length $0 < b.\mathrm{coeffs}.\mathrm{length}$) or $\deg r < \deg b$ (hence $r.\mathrm{coeffs}.\mathrm{length} < b.\mathrm{coeffs}.\mathrm{length}$).

\begin{theorem}[B\'ezout's Identity and Monic GCD]
For all $a, b \in K[X]$:
\begin{enumerate}
\item Letting $(g, s, t) = \mathrm{egcd}(a, b)$, we have $g = sa + tb$, $g \mid a$, $g \mid b$, and every common divisor $d$ of $a$ and $b$ divides $g$ (\texttt{egcd\_spec}, \texttt{poly\_bezout\_identity}).
\item $(\mathrm{egcd}(a, b)).1 = 0 \iff a = 0 \land b = 0$ (\texttt{egcd\_eq\_zero\_iff}).
\item If $a \ne 0 \lor b \ne 0$, rescaling by $(\mathrm{leadingCoeff}\,g)^{-1}$ yields a monic greatest common divisor $g'$ ($\mathrm{leadingCoeff}(g') = 1$) satisfying B\'ezout's identity and the universal gcd property (\texttt{poly\_bezout\_monic}).
\end{enumerate}
\end{theorem}
\begin{proof}
In the inductive step of \texttt{egcd\_spec}, we have $a = qb + r$, hence $r = a - qb$, and by induction $g = sb + tr$, $g \mid b$, $g \mid r$, and every common divisor of $b, r$ divides $g$. Substituting $r = a - qb$ gives $g = ta + (s - tq)b$. Since $g$ divides both $b$ and $r$, it divides $qb + r = a$. Any common divisor $d$ of $a$ and $b$ divides $a - qb = r$, hence divides $g$ by induction. Parts (2) and (3) follow directly from divisibility and invertibility of nonzero field elements.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{Polynomials.lean} (1{,}937 lines, 74{,}697 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero custom axioms, zero \texttt{native\_decide} calls, and zero external imports. Table~\ref{tab:axioms} lists all 29 audited declarations from \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Coefficient extensionality & \texttt{Poly.ext\_coeff} & \texttt{propext} \\
Evaluation preserves $+$ & \texttt{Poly.eval\_add} & \texttt{propext, Classical.choice, Quot.sound} \\
Evaluation preserves $\cdot$ & \texttt{Poly.eval\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Evaluation preserves powers & \texttt{Poly.eval\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
Evaluation of composition & \texttt{Poly.eval\_comp} & \texttt{propext, Classical.choice, Quot.sound} \\
Degree of sum bound & \texttt{Poly.natDegree\_add\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Degree of product (domain) & \texttt{Poly.natDegree\_mul\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Product nonzero (domain) & \texttt{Poly.mul\_ne\_zero\_poly} & \texttt{propext, Classical.choice, Quot.sound} \\
Leading coeff.\ of product & \texttt{Poly.leadingCoeff\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
$R[X]$ is integral domain & \texttt{Poly.polyIntegralDomain} & \texttt{propext, Classical.choice, Quot.sound} \\
Degree of power (domain) & \texttt{Poly.natDegree\_pow\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
$(X-a) \mid p - p(a)$ & \texttt{Poly.dvd\_sub\_C\_eval} & \texttt{propext, Classical.choice, Quot.sound} \\
Factor theorem (ring) & \texttt{Poly.factor\_theorem\_domain} & \texttt{propext, Classical.choice, Quot.sound} \\
Root bound theorem & \texttt{Poly.card\_roots\_le\_natDegree} & \texttt{propext, Classical.choice, Quot.sound} \\
Zero from many roots & \texttt{Poly.eq\_zero\_of\_many\_roots} & \texttt{propext, Classical.choice, Quot.sound} \\
Identity theorem & \texttt{Poly.identity\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Euclidean div.\ spec. & \texttt{Poly.divMod\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Euclidean div.\ uniqueness & \texttt{Poly.divMod\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Remainder zero iff dvd & \texttt{Poly.pmod\_eq\_zero\_iff\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
Remainder theorem & \texttt{Poly.remainder\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Factor theorem (field) & \texttt{Poly.factor\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange existence & \texttt{Poly.lagrange\_exists} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange uniqueness & \texttt{Poly.lagrange\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange exists unique & \texttt{Poly.lagrange\_exists\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange (\texttt{Fin n} form) & \texttt{Poly.lagrange\_exists\_fin} & \texttt{propext, Classical.choice, Quot.sound} \\
Extended GCD spec. & \texttt{Poly.egcd\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
B\'ezout identity in $K[X]$ & \texttt{Poly.poly\_bezout\_identity} & \texttt{propext, Classical.choice, Quot.sound} \\
GCD zero criterion & \texttt{Poly.egcd\_eq\_zero\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Monic B\'ezout GCD & \texttt{Poly.poly\_bezout\_monic} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 29-declaration Lean~4.37.1 kernel axiom audit of \texttt{Polynomials.lean} (namespace \texttt{PolynomialTheory}; verbatim output in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}